\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The best linear unbiased estimator of a scale parameter can be negative}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{question}{Question}

\newcommand{\RR}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{^{\top}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Negative values of the BLUE of a scale parameter]{The best linear unbiased estimator of a scale parameter can be negative}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
The best linear unbiased estimator of the scale parameter of a location-scale family is a linear combination of the
spacings of the ordered sample. Arnold, Balakrishnan and Nagaraja asked in 1992 whether it is always nonnegative.
Sarkadi and Bai, Sarkar and Wang proved this for laws with a log-concave density, and the general case was open. We show
that the answer is no. For every sample size $N\ge3$ there is a finite mixture of exponential laws, with a decreasing and
log-convex density, for which the estimator is negative with positive probability. For every $N\ge4$ there is such a law
with a symmetric unimodal density. Both bounds for $N$ are best possible. From $N=6$ on, two exponential laws are enough,
and moderate contamination suffices: for $N=10$ take the mean $1$ with probability $0.9$ and the mean $15$ with
probability $0.1$. An example with $N=3$ can be checked by hand. The reason is that rare outliers make two
neighboring spacings large at the same time, and a negative weight has to compensate for this. In the natural examples
negative values are very rare, but there are laws with four values for which the estimator is negative with
probability arbitrarily close to $1$. Two programs check the examples in exact arithmetic.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The estimator}

Let $F$ be a known distribution function with finite variance that is not concentrated in one point. We observe a sample
of size $N\ge2$ from the law of $\theta_1+\theta_2X$, where $X$ has the distribution function $F$, and where the location
$\theta_1\in\RR$ and the scale $\theta_2>0$ are unknown. Let $X^*_{(1)}\le\dots\le X^*_{(N)}$ be the ordered sample. The
best linear unbiased estimator (BLUE) $L$ of $\theta_2$ is the linear function $\sum_ia_iX^*_{(i)}$ with the least
variance among all those whose mean is $\theta_2$ for all $\theta_1$ and $\theta_2$. It goes back to Lloyd \cite{Lloyd}.
If the mean does not depend on $\theta_1$, then $\sum_ia_i=0$. So $L$ is a linear function of the spacings
$Z^*_i=X^*_{(i+1)}-X^*_{(i)}$, $1\le i\le N-1$, and we call their coefficients in $L$ the \emph{weights}. Let
$Z=(Z_1,\dots,Z_{N-1})\T$ be the vector of the spacings of a sample from $F$ itself, $\mu$ its mean and $\Sigma$ its
covariance matrix. Then $Z^*$ has the law of $\theta_2Z$, and
\begin{equation}\label{eq:L}
  L=\frac{\mu\T\Sigma^{-1}Z^*}{\mu\T\Sigma^{-1}\mu}
\end{equation}
\cite[Proposition 2.1]{BP}. For example, let $F$ be the exponential law with mean $1$, and let $N=3$. Then $Z_1$ and
$Z_2$ are independent and exponential with the means $1/2$ and $1$. So $\Sigma$ is diagonal with the entries $1/4$ and
$1$, hence $\Sigma^{-1}\mu=(2,1)\T$, $\mu\T\Sigma^{-1}\mu=2$ and $L=Z^*_1+\frac12Z^*_2$. If we observe $5$, $7$ and $13$,
then the estimate of the scale is $2+3=5$.

So $F$ is one fixed law, the observations are independent and have the same distribution, and $\theta_2$ is the only scale parameter. This is
also true if $F$ is a mixture, as in most of our examples. The words \emph{contamination} and \emph{outlier} below describe the shape of $F$.
They do not mean that some observations have another distribution than the rest.

\subsection{The question}

Both weights in this example are positive. In general nothing in \eqref{eq:L} prevents a weight from being negative, and
then $L$ can take negative values, although $\theta_2$ is positive. Arnold, Balakrishnan and Nagaraja raised this
question in Remark 4 on page 174 of their textbook \cite{ABN}. We know the remark only from \cite{BP} and from a note of
Papadatos \cite{Pnote}, who states it as a conjecture of Balakrishnan. In our words it is the following.

\begin{question}
Let $Z$ be the vector of the spacings of a sample of size $N\ge3$ from a law with finite and positive variance, let $\mu$
be the mean and $\Sigma$ the covariance matrix of $Z$. Is it true that $\mu\T\Sigma^{-1}Z\ge0$ with probability one?
Equivalently, are all components of $\Sigma^{-1}\mu$ nonnegative?
\end{question}

\subsection{What was known}

If the spacings are pairwise nonpositively correlated, then $\Sigma^{-1}$ has no negative entry and $L\ge0$ \cite{BSW},
\cite[Theorem 4.1]{BP}. Sarkadi \cite{Sarkadi} and Bai, Sarkar and Wang \cite{BSW} proved that $L\ge0$ if $F$ has a
log-concave density. The result in \cite{BSW} holds for every selection of order statistics. By a theorem of Burkschat it
is enough that $F$ and $1-F$ are log-concave \cite[Theorem 3.5]{B1}, see \cite[p.\ 252]{P}. For $N=2$, and for symmetric
laws if $N=3$, the estimator is a positive multiple of the range.

Laws with positively correlated spacings are easy to find, but the published examples still have positive weights: the
values $0,3,4$ with the probabilities $\frac1{15},\frac1{15},\frac{13}{15}$ \cite[Example 4.1]{BP} and the gamma law with
shape parameter $\frac12$ \cite{Umbach}, both for $N=3$. Umbach \cite{Umbach} found a necessary and sufficient condition
for three order statistics. That paper reports that positivity was generally believed, and it hoped for a proof.
Papadatos \cite{Pnote} gave examples of nonnegative vectors $Z$ for which $\mu\T\Sigma^{-1}Z$ takes negative values, but
these are not spacings of a sample. For several samples of generalized order statistics from generalized Pareto laws,
which is a wider model, Burkschat \cite{B2} gave an example in which the BLUE takes negative values. We know only the
summary of this paper. For one complete sample from a generalized Pareto law this is impossible, see
Proposition~\ref{prop:pareto}. Papadatos wrote later that for ordinary order statistics \emph{the general case remains
unsolved} \cite[p.\ 251]{P}, and we have not found an answer since then.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $N\ge3$.
\begin{enumerate}
\item[(a)] There is a finite mixture of exponential laws for which $L$ is negative with positive probability.
\item[(b)] If $N\ge4$, then there is also a finite mixture of uniform laws on intervals $[-r,r]$ with this property.
\item[(c)] There is a law with finitely many values for which $L$ is negative with probability greater than $1/e$.
\end{enumerate}
\end{theorem}

The density in (a) is decreasing and log-convex, the failure rate is decreasing, and all moments are finite. The density
in (b) is symmetric and unimodal. The bounds for $N$ are best possible by what was said above. The proof uses outliers of
many different sizes. From six observations on, two exponential laws are enough.

\begin{theorem}\label{thm:two}
Let $N\ge6$, $0<\eps<1$, and let $F$ be the mixture of the exponential laws with the means $1$ and $\eps^{-9/4}$ that
have the weights $1-\eps$ and $\eps$. If $\eps$ is small enough, then the weight of $Z^*_{N-2}$ is negative, and $L$ is
negative with positive probability.
\end{theorem}

Much smaller means also do. Table~\ref{tab:two} in Section~\ref{sec:examples} shows, for example, that for $N=10$ and
$\eps=\frac1{10}$ the mean $15$ is enough. In such examples negative values are very rare. This is not so in general.

\begin{theorem}\label{thm:likely}
For every $\eta>0$ and every sufficiently large $N$ there is a law with four values for which $L$ is negative with
probability greater than $1-\eta$.
\end{theorem}

The best linear invariant estimator of $\theta_2$ is a positive multiple of $L$ \cite[Lemma 2.1]{BP}. So all results hold
for this estimator as well.

\subsection{The reason}

Up to a positive factor the weights are the coefficients $c_i$ for which $\sum_ic_iZ_i$ is as close as possible to the
constant $1$ in mean square (Lemma~\ref{lem:signs}). Suppose that nearly all samples look like samples from a law with
light tails, but that now and then there are outliers. Then the first $N-2$ spacings are ordinary in nearly all samples,
and this fixes their coefficients. If a sample has two outliers, its last two spacings are large together. Already the
term $c_{N-2}Z_{N-2}$, with the coefficient that was fixed before, is then far above $1$, and a negative coefficient of
$Z_{N-1}$ has to compensate for this. If the outliers have many different sizes, then samples of this kind contribute
much to the mean of $Z_{N-2}Z_{N-1}$, but little to the mean of $Z_{N-2}^2$, because the smaller one of two outliers is
usually much smaller than the larger one. In Theorems~\ref{thm:two} and~\ref{thm:likely} the same happens with more
outliers and other neighboring spacings.

\section{The signs of the weights}

Let $E=(\E Z_iZ_j)$ be the matrix of the second moments of the spacings.

\begin{lemma}\label{lem:signs}
\begin{enumerate}
\item[(i)] The matrices $\Sigma$ and $E$ are positive definite.
\item[(ii)] The vector $c=E^{-1}\mu$ is the only one for which $\E(1-c\T Z)^2$ is minimal. We have $0<\mu\T c<1$,
$L=c\T Z^*/(\mu\T c)$ and $\Var L=\theta_2^2\,(1-\mu\T c)/(\mu\T c)$.
\item[(iii)] We have $L\ge0$ with probability one if and only if all components of $c$ are nonnegative.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $a<b$ be two points of the support of $F$, let $1\le i\le N-1$, and let $\delta>0$ be small. With positive
probability $i$ observations are at distance less than $\delta$ from $a$ and the others at distance less than $\delta$
from $b$. Then $Z$ differs in every component by less than $2\delta$ from $b-a$ times the $i$th unit vector. With positive
probability all observations are near $a$, and then $Z$ is near $0$. So if $v\T Z$ is constant with probability one, then
$(b-a)v_i=0$ for all $i$. This proves (i), since $E=\Sigma+\mu\mu\T$. If $c_i<0$ for some $i$, it also shows that
$c\T Z<0$ with positive probability, and the other direction of (iii) is clear once we know (ii).

We have $\E(1-v\T Z)^2=1-2v\T\mu+v\T Ev$, which is minimal exactly for $v=c$. From $(\Sigma+\mu\mu\T)c=\mu$ we get
$c=(1-g)\Sigma^{-1}\mu$ with $g=\mu\T c$. Hence $g=(1-g)s$ with $s=\mu\T\Sigma^{-1}\mu>0$, so $g=s/(1+s)$, and
\eqref{eq:L} becomes $L=c\T Z^*/g$. Its variance is $\theta_2^2/s$.
\end{proof}

From now on $c$ always denotes the vector $E^{-1}\mu$, and we use the word \emph{weight} also for its components. They
have the same signs as the coefficients of $L$.

\begin{lemma}\label{lem:last}
Let $V=(V_1,\dots,V_m)\T$ and $T$ have finite second moments, and let $V_1,\dots,V_m,T$ be linearly independent. Put
$A=(\E V_iV_j)$, $w=A^{-1}\,\E V$ and $b=\E(TV)$. If $\E(1-v\T V-tT)^2$ is minimal, then
\[
  t=\frac{\E T-b\T w}{\E T^2-b\T A^{-1}b},\qquad\text{and the denominator is positive.}
\]
\end{lemma}

\begin{proof}
The minimum satisfies $Av+tb=\E V$ and $b\T v+t\,\E T^2=\E T$. Insert $v=w-tA^{-1}b$ into the second equation. The
denominator is the minimum of $\E(T-u\T V)^2$ over all $u$.
\end{proof}

\section{Examples}\label{sec:examples}

\subsection{Three observations}

Let $N=3$ and $S=1-F$. The spacing $Z_i$ is the length of the set of all $x$ for which exactly $i$ observations are at
most $x$. So $\E Z_1=3A$, $\E Z_2=3B$, $\E Z_1^2=6C$ and $\E Z_1Z_2=6D$ with
\begin{align*}
  A&=\int F(x)S(x)^2\,dx, & C&=\iint_{x<y}F(x)S(y)^2\,dx\,dy,\\
  B&=\int F(x)^2S(x)\,dx, & D&=\iint_{x<y}F(x)\bigl(F(y)-F(x)\bigr)S(y)\,dx\,dy .
\end{align*}
Solving two linear equations we see that the second weight is negative if and only if $CB<DA$. This is one half of the
condition in \cite{BP} and \cite{Umbach}.

Let $U$ and $V$ be uniform on $(0,1)$. Let $X=V$ with probability $q=\frac{49}{50}$, and let $X=\min(1/U,T)$ with
probability $p=\frac1{50}$, where $T=10^{12}$. So a uniform law is contaminated with two percent of a Pareto law that is
cut at $T$ to make the variance finite. Here $S(x)=1-qx$ for $0\le x<1$, $S(x)=p/x$ for $1\le x<T$, and $S(x)=0$ for
$x\ge T$. With $\ell=\ln T$, which is between $27.631$ and $27.632$, we get
\begin{align*}
  A&\ge\int_0^1qx(1-qx)^2dx=\frac q2-\frac{2q^2}3+\frac{q^3}4>0.0850,\\
  B&\le\int_0^1q^2x^2(1-qx)\,dx+\int_1^T\frac px\,dx=\frac{q^2}3-\frac{q^3}4+p\ell<0.6375,\\
  C&\le\int_0^1\frac{qy^2}2(1-qy)^2dy+\int_1^Ty\,\frac{p^2}{y^2}\,dy
    =\frac q2\Bigl(\frac13-\frac q2+\frac{q^2}5\Bigr)+p^2\ell<0.0285 .
\end{align*}
In $D$ we take only the part with $y\ge1$. The points with $x<1$ and with $x\ge1$ contribute at least
\[
  p\ell\Bigl(\frac q2-\frac{q^2}3\Bigr)-\frac{p^2q}2>0.0936\qquad\text{and}\qquad
  qp^2\Bigl(\frac{\ell^2}2-\ell\Bigr)>0.1388 .
\]
Hence $DA>0.2324\cdot0.0850>0.0197$ and $CB<0.0285\cdot0.6375<0.0182$, and the second weight is negative. The price for
this short computation is the large number $T$.

\subsection{Two exponential laws}

Let $F$ be the mixture $(1-\eps)\,\Exp(1)+\eps\,\Exp(T)$, where $\Exp(T)$ is the exponential law with mean $T$. Such laws
are used for life times when a small part of a population is different from the rest. The moments of the spacings are
rational if $\eps$ and $T$ are (see Section~\ref{sec:two}), so the signs can be decided without rounding.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccccc}
\toprule
 & $N=6$ & $7$ & $8$ & $9$ & $10$ & $12$ & $15$ & $20$\\
\midrule
$\eps=0.20$ & none & none & none & 24 & 18 & 14 & 11 & 9\\
$\eps=0.10$ & none & 40 & 25 & 19 & 15 & 12 & 9 & 7\\
$\eps=0.05$ & 50 & 25 & 19 & 15 & 13 & 11 & 9 & 7\\
$\eps=0.02$ & 121 & 67 & 47 & 36 & 29 & 15 & 11 & 8\\
\bottomrule
\end{tabular}
\caption{The smallest integer $T\ge2$ for which the mixture $(1-\eps)\,\Exp(1)+\eps\,\Exp(T)$ has a negative weight. The
word \emph{none} means that a search up to $T=10^7$ found no negative weight.}
\label{tab:two}
\end{table}

For $N=10$, $\eps=\frac1{10}$ and $T=50$ the weights in $L$ of $Z^*_1,\dots,Z^*_9$ are, rounded,
\[
  1.9944,\ \ 1.6795,\ \ 1.3133,\ \ 0.7242,\ \ 0.1101,\ \ -0.0075,\ \ -0.0048,\ \ 0.0011,\ \ 0.0032 .
\]
If $T$ is extremely large, all weights can be positive again, for example for $T=10^{12}$. More components help if $N$ is
small. There is a negative weight for $N=5$ and the means $1,50,1000$ with the weights $0.96,0.03,0.01$, for $N=4$ if the
mean $100^j$ has the weight $\frac1{6\cdot100^j}$ for $j=1,2,3$ and the mean $1$ has the rest, and for $N=3$ if the mean
$100^j$ has the weight $\frac1{7\cdot100^j}$ for $1\le j\le6$ and the mean $1$ has the rest. A numerical search found no
negative weight with fewer components, that is, with fewer than three for $N=5$, four for $N=4$ and seven for $N=3$.

The same happens for the contaminated normal law $(1-\eps)\,\mathcal N(0,1)+\eps\,\mathcal N(0,\tau^2)$, a common model
for outliers. For $N=20$, $\eps=0.05$ and $\tau=10$ numerical integration in floating point gives the weight $-0.0047$
for $Z^*_2$ and $Z^*_{18}$, and positive weights for the other spacings.

\subsection{Few values}\label{sec:few}

Let $N=8$, and let $X$ take the values $0,12,13$ with the probabilities $\frac1{16},\frac3{16},\frac{12}{16}$. The weights
are, rounded,
\[
  0.1620,\ \ 0.1799,\ \ 0.2415,\ \ 0.3518,\ \ 0.3495,\ \ 0.1887,\ \ -0.0094 .
\]
So for the sample $12,12,12,12,12,12,12,13$ the estimate is $-0.0094$, while $\theta_2=1$. The probability of a negative
value is $26259/2^{29}$, about $0.00005$. A law with few values is as good as a law with a density: if we add to $X$ a
small independent normal variable, then the moments of the spacings change little, and by Lemma~\ref{lem:signs}(i) a
negative weight stays negative.

The next example is of another kind. Let $N=20$, and let $X$ take the values $0,10^{-80},1,10$ with the probabilities
$0.39996$, $0.59994$, $0.00008$, $0.00002$. So $X$ is nearly always $0$ up to a tiny error, and very rarely an outlier.
Here the weights of $Z^*_2,\dots,Z^*_{14}$ are negative, and $\Prob(L<0)=0.9959$, rounded. In almost all samples the
estimate of the scale is a negative number, though one that is very close to $0$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

Let $Y$ be a random variable whose law is
\begin{enumerate}
\item[(a)] the exponential law with mean $1$,
\item[(b)] the uniform law on $[-1,1]$, where $N\ge4$, or
\item[(c)] given by $\Prob(Y=0)=1-\frac1N$ and $\Prob(Y=1)=\frac1N$.
\end{enumerate}
Put $\Lambda=16$. For $n>\Lambda$ let $R$ be independent of $Y$ with $\Prob(R=2^j)=p_j=\frac\Lambda n2^{-j}$ for
$1\le j\le n$ and $\Prob(R=1)=1-p$, where $p=\sum_jp_j<\Lambda/n$. Let $F$ be the law of $X=RY$. It is of the kind that is
needed in Theorem~\ref{thm:main}. We fix $N$ and let $n$ tend to infinity.

The sample consists of $X_a=R_aY_a$, $1\le a\le N$. We call $X_a$ an \emph{outlier} if $R_a>1$, and $K$ is the number of
outliers. Let $J=\{1,\dots,N-2\}$ in the cases (a) and (c), and $J=\{2,\dots,N-2\}$ in case (b). So always $N-2\in J$. We
write $\E_0$ for means that belong to a sample from the law of $Y$. Note that $\E Y^2\le2$ and $\E|Y|\le1$.

\medskip
\emph{Step 1: the spacings in $J$ behave as in a sample from $Y$.} We claim that $\E Z_i\to\E_0Z_i$ and
$\E Z_iZ_j\to\E_0Z_iZ_j$ for $i,j\in J$. On the event $K=0$, whose probability tends to $1$, we have a sample from $Y$.
Let $Q$ be the second largest of the numbers $|X_1|,\dots,|X_N|$. At most one observation has an absolute value above $Q$.
So $X_{(2)}$ and $X_{(N-1)}$ lie in $[-Q,Q]$, and $0\le X_{(1)}\le Q$ if $Y\ge0$. Hence $0\le Z_i\le2Q$ for $i\in J$, and
it is enough to show that $\E(Q^2;K\ge1)\to0$. Now $Q^2\le\sum_{a<b}\min(|X_a|,|X_b|)^2$. For one pair $a<b$ the event that
$K\ge1$ and neither $X_a$ nor $X_b$ is an outlier contributes at most $Np\,\E Y^2\le2Np$, the event that exactly one of
them is an outlier at most $2p\,\E Y^2\le4p$, and the event that both are outliers at most
\[
  \sum_{j,k}p_jp_k4^{\min(j,k)}\,\E Y^2\le4\sum_{j\le k}p_jp_k4^j=\frac{4\Lambda^2}{n^2}\sum_{j\le k}2^{j-k}
  \le\frac{8\Lambda^2}n .
\]
All three bounds tend to $0$.

\medskip
\emph{Step 2: the coefficients that belong to $J$.} Let $A=(\E Z_iZ_j)_{i,j\in J}$ and $w=A^{-1}(\E Z_i)_{i\in J}$. By
Step 1 and Lemma~\ref{lem:signs}(i) $w$ converges to the solution $w^0$ of the equations
$\sum_{j\in J}\E_0[Z_iZ_j]\,w^0_j=\E_0Z_i$, $i\in J$. This solution is
\[
  \text{(a)}\ \ w^0_i=\frac{N-i}{N-1},\qquad\text{(b)}\ \ w^0_i=\frac{N+2}{2(N-2)},\qquad\text{(c)}\ \ w^0_i=1 .
\]
To see this, write $[i=j]$ for $1$ if $i=j$ and for $0$ otherwise, and insert the known moments. They are
$\E_0Z_i=\frac1{N-i}$ and $\E_0Z_iZ_j=\frac{1+[i=j]}{(N-i)(N-j)}$ in case (a), and $\E_0Z_i=\frac2{N+1}$ and
$\E_0Z_iZ_j=\frac{4(1+[i=j])}{(N+1)(N+2)}$ in case (b). In case (c) at most one spacing is not $0$, and it is equal to
$1$. So all $w_i$ are positive for large $n$. Let $\omega=w^0_{N-2}$.

\medskip
\emph{Step 3: an upper bound.} We have $\E R\le1+\Lambda$. Moreover $Z_{N-1}\le\sum_a|X_a|$ if $Y\ge0$, and
$Z_{N-1}\le2\sum_a|X_a|$ in case (b), where $\E|Y|=\frac12$. So $\E Z_{N-1}\le17N$ in the cases (a) and (b), and
$\E Z_{N-1}\le17$ in case (c).

\medskip
\emph{Step 4: a lower bound.} Let $e=\E\max(Y,0)$, so $e=1$, $\frac14$, $\frac1N$ in the three cases. We claim that
\begin{equation}\label{eq:lower}
  \liminf_{n\to\infty}\E Z_{N-2}Z_{N-1}\ge\tfrac12N(N-1)\Lambda^2e^2 .
\end{equation}
Let $a\ne b$ and $j<k$. Consider the event that $R_a=2^j$, $R_b=2^k$, $Y_a>0$, $Y_b>0$, and that no other observation is
an outlier. Let $X_a\wedge X_b$ and $X_a\vee X_b$ be the smaller and the larger one of $X_a$ and $X_b$, and let $M$ be the
maximum of the other observations. If $M\le X_a\wedge X_b$, then
$Z_{N-2}Z_{N-1}=(X_a\wedge X_b-M)(X_a\vee X_b-X_a\wedge X_b)$. Otherwise this product is not positive. So in both cases
\[
  Z_{N-2}Z_{N-1}\ge X_aX_b-X_a^2-\max(M,0)(X_a+X_b).
\]
Since $\E\max(M,0)\le N$, the contribution of the event to $\E Z_{N-2}Z_{N-1}$ is at least
\[
  (1-p)^{N-2}p_jp_k\bigl(2^{j+k}e^2-2\cdot4^j-2N2^k\bigr)
  =(1-p)^{N-2}\frac{\Lambda^2}{n^2}\bigl(e^2-2\cdot2^{j-k}-2N2^{-j}\bigr).
\]
The sum over $j<k$ is at least $(1-p)^{N-2}\frac{\Lambda^2}{n^2}\bigl(\frac{n(n-1)}2e^2-2n-2Nn\bigr)$. This tends to
$\frac12\Lambda^2e^2$, and there are $N(N-1)$ pairs $(a,b)$.

\medskip
\emph{Step 5: conclusion.} The product of $\omega$ and the right side of \eqref{eq:lower} is $256N$ in case (a) and
$\frac{128(N-1)}N\ge85$ in case (c). In case (b) it is $4N\frac{(N-1)(N+2)}{N-2}\ge36N$, because
$(N-1)(N+2)-9(N-2)=(N-4)^2$. So by Step 3 we have for large $n$
\begin{equation}\label{eq:compare}
  \E Z_{N-1}<w_{N-2}\,\E Z_{N-2}Z_{N-1}.
\end{equation}

In the cases (a) and (c) we apply Lemma~\ref{lem:last} to $V=(Z_i)_{i\in J}$ and $T=Z_{N-1}$. All $b_i=\E Z_iZ_{N-1}$ are
nonnegative and all $w_i$ are positive. So $\E T-b\T w\le\E Z_{N-1}-w_{N-2}\E Z_{N-2}Z_{N-1}<0$ by \eqref{eq:compare}, and
$c_{N-1}<0$. In case (b) the law of $X$ is symmetric, so $(Z_{N-1},\dots,Z_1)$ has the same law as $(Z_1,\dots,Z_{N-1})$,
and $c_i=c_{N-i}$. So $c\T Z=\sum_{i\in J}c_iZ_i+c_{N-1}T$ with $T=Z_1+Z_{N-1}$, and we apply the lemma to this $T$. By
symmetry $\E T=2\,\E Z_{N-1}$, $w_2=w_{N-2}$ and $\E Z_1Z_2=\E Z_{N-2}Z_{N-1}$. Therefore
$\E T-b\T w\le2\bigl(\E Z_{N-1}-w_{N-2}\E Z_{N-2}Z_{N-1}\bigr)<0$, and again $c_{N-1}<0$.

By Lemma~\ref{lem:signs} this proves (a) and (b). In case (c) consider the event that there is no outlier, that $N-1$
observations are $0$ and one is $1$. Then $Z_{N-1}=1$ is the only spacing that is not $0$, and $L<0$. The probability of
this event is $(1-p)^N(1-\frac1N)^{N-1}$. It tends to $(1-\frac1N)^{N-1}$, which is greater than $1/e$. \qed

\medskip
In case (b) we can also take a normal law with mean $0$ for $Y$, or any other symmetric law with a log-concave density,
if $\Lambda$ is large enough. The only property of $w^0$ that we need is $w^0_{N-2}>0$. It holds because the spacings of
such a sample are nonpositively correlated \cite{BSW}. So for every $N\ge4$ the BLUE can be negative for a finite mixture
of normal laws with mean $0$.

\section{Proof of Theorem~\ref{thm:two}}\label{sec:two}

Put $\eps=\delta^4$ and $G=\delta^{-9}=\eps^{-9/4}$. We think of the observations as lives. With probability $1-\eps$ a
life is \emph{short}, with mean $1$, and with probability $\eps$ it is \emph{long}, with mean $G$. For $1\le r\le N-1$ let
$U_r=Z_{N-r}$. This is the time from the moment when only $r$ lives are left to the next death. Let $a_r$ and $b_r$ be
the numbers of short and long lives among these $r$. Exponential laws have no memory. So, given all these numbers, the
variables $U_r$ are independent, and $U_r$ is exponential with the rate $a_r+b_r/G$. Its mean is $G/r$ if $a_r=0$, and at
most $1$ if $a_r\ge1$.

Let $P_r$ be the probability that $a_r=0$. If there are exactly $r$ long lives, then $a_r=0$ unless a long life ends
before a short one, which has probability $O(1/G)$. More than $r$ long lives have probability $O(\eps^{r+1})$. So
$P_r=\binom Nr\eps^r(1+O(\eps))$. Here and below the constants in $O$ depend only on $N$, and limits are for $\delta\to0$.
If $a_r=0$, then $a_s=0$ for all $s<r$. Therefore
\begin{align}
  \E U_r&=P_r\frac Gr+O(1),\qquad\E U_r^2=P_r\frac{2G^2}{r^2}+O(1),\label{eq:one}\\
  \E U_rU_s&=P_r\frac{G^2}{rs}+P_s\frac Gs\Bigl(\frac1{r-s}+o(1)\Bigr)+O(1)\qquad(r>s).\label{eq:mix}
\end{align}
The second term in \eqref{eq:mix} comes from the event $a_r\ge1$, $a_s=0$. Up to events of probability $O(\eps^{s+1})$ and
$O(\eps^s/G)$ there are then exactly $s$ long lives, and $a_r=r-s$, $b_r=s$. Note that $P_rG$ has the order
$\delta^{4r-9}$ and $P_rG^2$ the order $\delta^{4r-18}$. For $r\ge5$ both tend to $0$, and with probability tending to $1$
all lives are short. So
\begin{equation}\label{eq:body}
  \E U_r\to\frac1r,\qquad\E U_rU_s\to\frac{1+[r=s]}{rs}\qquad(r,s\ge5).
\end{equation}

Let $d_r=c_{N-r}$. These numbers solve the equations $\sum_s\E[U_rU_s]\,d_s=\E U_r$ for $1\le r\le N-1$. We show that
$d_2<0$ for small $\delta$.

\medskip
\emph{Step 1: first bounds.} Let $\nu_r=\delta^{2r-9}$ for $r\le4$ and $\nu_r=1$ for $r\ge5$. We divide the $r$th equation
by $\nu_r$ and use the unknowns $y_r=\nu_rd_r$. By \eqref{eq:one} the diagonal entries of the new matrix with $r\le4$ tend
to $\frac2{r^2}\binom Nr$. The entries with $r\ne s$ tend to $0$ unless $r,s\ge5$. To see this let $r>s$ and $s\le4$. The
three terms of \eqref{eq:mix}, divided by $\nu_r\nu_s$, are of the orders $\delta^{2(r-s)}$, $\delta^{9-2(r-s)}$ and
$\delta^{18-2r-2s}$ if $r\le4$, and of the orders $\delta^{4r-9-2s}$, $\delta^{2s}$ and $\delta^{9-2s}$ if $r\ge5$, and
all exponents are positive. Also $\E U_r/\nu_r\to0$ for $r\le4$. So the limit of the system splits, and with
\eqref{eq:body} we get $y_r\to0$ for $r\le4$ and
\[
  d_r\to\frac r{N-4}\qquad(5\le r\le N-1).
\]
Hence $d_1=o(\delta^7)$, $d_2=o(\delta^5)$, $d_3=o(\delta^3)$ and $d_4=o(\delta)$. The third bound can be improved. In the
third equation the right side and the terms with $s\ge5$ are $O(1)$, and the terms with $s=4,2,1$ are
$O(\delta^{-2})o(\delta)$, $O(\delta^{-6})o(\delta^5)$ and $O(\delta^{-6})o(\delta^7)$. So
$d_3\,\E U_3^2=o(\delta^{-1})$. Since $\E U_3^2$ has the order $\delta^{-6}$, this gives $d_3=o(\delta^5)$.

\medskip
\emph{Step 2: the first equation.} We divide it by $P_1G$, which has the order $\delta^{-5}$. The terms with $s=4,3,2$ are
$O(\delta^{-5})o(\delta)$, $O(\delta^{-6})o(\delta^5)$ and $O(\delta^{-10})o(\delta^5)$, so they disappear in the limit. By
\eqref{eq:one} and \eqref{eq:mix} the others give
\[
  2Gd_1\to g:=1-\sum_{r=5}^{N-1}\frac r{N-4}\cdot\frac1{r-1}.
\]

\emph{Step 3: the second equation.} We divide it by $P_2G$, which has the order $\delta^{-1}$. The right side tends to
$\frac12$. The terms with $s=4,3$ are $O(\delta^{-2})o(\delta)$ and $O(\delta^{-6})o(\delta^5)$ and disappear. The term
with $s=1$ is $\bigl(\frac12P_2G^2+O(\delta^{-5})\bigr)d_1$, and after the division it tends to $\frac14g$. The terms with
$s=r\ge5$ tend to $\frac r{N-4}\cdot\frac1{2(r-2)}$. So
\begin{align*}
  \frac{d_2\,\E U_2^2}{P_2G}&\to\frac12-\frac g4-\sum_{r=5}^{N-1}\frac r{2(N-4)(r-2)}\\
  &=\frac1{4(N-4)}\Bigl(1-\sum_{r=5}^{N-1}\Bigl(\frac4{r-2}-\frac1{r-1}\Bigr)\Bigr).
\end{align*}
For the last equation use $\frac r{r-1}=1+\frac1{r-1}$ and $\frac r{r-2}=1+\frac2{r-2}$. All terms of the last sum are
positive, and for $N\ge6$ it contains the term $\frac43-\frac14=\frac{13}{12}$ with $r=5$. So the limit is negative, and
$d_2=c_{N-2}<0$ for small $\delta$. \qed

\section{How likely is a negative value?}

By Cantelli's inequality
\begin{equation}\label{eq:cantelli}
  \Prob(L<0)\le\frac{\Var L}{\Var L+\theta_2^2}.
\end{equation}
So negative values are rare whenever $L$ is a good estimator. For mixtures of two exponential laws with $N=10$ and
$\eps=\frac1{10}$ the probability is about $4\cdot10^{-7}$ if $T=20$, and about $2\cdot10^{-5}$ if $T=50$. Replacing $L$ by
$\max(L,0)$ never increases the error, but the new estimator is neither linear nor unbiased. On the other hand, $L$ is
negative in nearly all samples in the second example of Section~\ref{sec:few}. By \eqref{eq:cantelli} the variance of $L$
must then be large. The rare outliers make $L$ very large, and in the other samples $L$ is negative but close to $0$. We
now show that the probability can be as close to $1$ as we like.

\begin{proof}[Proof of Theorem~\ref{thm:likely}]
Let $\gamma=N^{-2/3}$, $0<p<1$ and $0<\delta<1$. Let $X$ have the values $0$, $\delta$, $1$, $3$ with the probabilities
$\frac{1-p}2$, $\frac{1-p}2$, $p(1-\gamma)$, $p\gamma$. We call the values $1$ and $3$ outliers.

First let $\delta\to0$ and keep the rest fixed. Then $X$ differs by at most $\delta$ from a variable $X'$ with the values
$0,1,3$. So the moments of the spacings converge to those for $X'$, and by Lemma~\ref{lem:signs}(i) the weights $c_i$
converge to the weights $c'_i$ for $X'$.

Now let $p\to0$. For a sample from $X'$ we have $Z_{N-k}\ne0$ only if there are at least $k$ outliers. Let
$V_1,\dots,V_k$ be independent with $\Prob(V_i=1)=1-\gamma$ and $\Prob(V_i=3)=\gamma$, and let $V_{(1)}\le\dots\le V_{(k)}$
be the same numbers in increasing order. Put $D_k=V_{(1)}$ and $D_l=V_{(k-l+1)}-V_{(k-l)}$ for $1\le l<k$. Then
\[
  \E Z_{N-k}Z_{N-l}=\binom Nkp^k\bigl(\E D_kD_l+O(p)\bigr)\quad(l\le k),\qquad\E Z_{N-k}Z_{N-l}=O(p^{k+1})\quad(l>k),
\]
and $\E Z_{N-k}=\binom Nkp^k(\E D_k+O(p))$. We divide the equation with number $N-k$ of the system for the $c'_i$ by
$\binom Nkp^k$. In the limit we get a triangular system with the positive diagonal entries $\E D_k^2$. So
$c'_{N-k}\to x_k$, where
\[
  \E D_k\Bigl(\sum_{l=1}^kx_lD_l-1\Bigr)=0\qquad(1\le k\le N-1).
\]
Let $S_k$ be the number of the $V_i$, $i\le k$, with the value $3$. It has the binomial law with the parameters $k$ and
$\gamma$. If $S_k=k$, then $D_k=3$ and the other $D_l$ are $0$. If $S_k=l<k$, then $D_k=1$, and if in addition $l\ge1$,
then $D_l=2$. All others are $0$. So the equation is
\begin{equation}\label{eq:tri}
  (1+8\gamma^k)\,x_k=1+2\gamma^k-2\sum_{l=1}^{k-1}\Prob(S_k=l)\,x_l .
\end{equation}

Let $N\to\infty$. We claim that $x_k\to-1$ uniformly for $\frac N4\le k\le\frac{3N}4$. By \eqref{eq:tri} we have
$|x_k|\le1+2\max_{l<k}|x_l|$, and so $|x_k|<2^k$. Moreover $\Prob(S_k=l)\le(k\gamma)^l/l!$. Let
$m=\lfloor N^{1/2}\rfloor$. For $k\le m$ we have $k\gamma\le N^{-1/6}$, and the sum in \eqref{eq:tri} is at most
$\sum_{l\ge1}(2N^{-1/6})^l/l!$ in absolute value. This tends to $0$, and so $x_k\to1$ uniformly for $1\le k\le m$. Now let
$\frac N4\le k\le\frac{3N}4$. Then $\frac14N^{1/3}\le k\gamma\le N^{1/3}$, so $\Prob(S_k=0)\le e^{-k\gamma}\to0$. The terms
with $l>m$ add up to at most $\sum_{l>m}(2N^{1/3})^l/l!\le\sum_{l>m}(2eN^{1/3}/m)^l$, and this tends to $0$, also without
the factor $2^l$. So $\Prob(1\le S_k\le m)\to1$, the sum in \eqref{eq:tri} tends to $1$, and $x_k\to1-2=-1$.

Let $N$ be so large that $x_k<0$ for all these $k$. Choose $p$ small, and then $\delta$ small, such that $c_{N-k}<0$ for
all these $k$. If there is no outlier in the sample, and if the value $\delta$ occurs exactly $k$ times, then
$Z_{N-k}=\delta$ is the only spacing that is not $0$, and $L<0$. So $\Prob(L<0)$ is at least $(1-p)^N$ times the
probability that a binomial variable with the parameters $N$ and $\frac12$ lies between $\frac N4$ and $\frac{3N}4$. The
second factor tends to $1$ for $N\to\infty$, and the first one is close to $1$ if $p$ is small.
\end{proof}

The number $N$ does not have to be very large. For $N=216$ we have $x_k<0$ for $31\le k\le215$, and the example with
$N=20$ in Section~\ref{sec:few} is of the same kind with other parameters.

\section{Two remarks}\label{sec:remarks}

\subsection{Selected order statistics}

Umbach \cite{Umbach} also left open whether the asymptotically best linear unbiased estimator of $\theta_2$ from a few
order statistics of a large sample is always positive. For three order statistics $X^*_{(n_1)},X^*_{(n_2)},X^*_{(n_3)}$
with $n_i/N\to p_i$ the answer is no for a simple reason: the density at the three quantiles decides about the
covariances, and it can be chosen independently of the distances of the quantiles. Let $f=1$ on $(0,\frac34)$ and
$f=\frac1{10}$ on $(\frac34,\frac{13}4)$, and let $(p_1,p_2,p_3)=(\frac14,\frac12,\frac{19}{25})$. The quantiles are
$u_1=\frac14$, $u_2=\frac12$ and $u_3=\frac{17}{20}$. For $i\le j$ the covariance of the $i$th and the $j$th order
statistic, multiplied by $N$, tends to $p_i(1-p_j)/(f(u_i)f(u_j))$. So the two spacings have in the limit the means
$\frac14$ and $\frac7{20}$, and $N$ times the variance of the first one and their covariance tend to $\frac3{16}$ and
$\frac{19}{40}$. The weight of the second spacing is a positive multiple of
$\frac3{16}\cdot\frac7{20}-\frac{19}{40}\cdot\frac14=-\frac{17}{320}$. The quantile function is a Lipschitz function here,
so the covariances do converge, and the BLUE from these three order statistics also has a negative weight if $N$ is large.

\subsection{Generalized Pareto laws}

Heavy tails alone do not make a weight negative.

\begin{proposition}\label{prop:pareto}
For a complete sample from a generalized Pareto law with finite variance all weights of the BLUE of the scale parameter are
positive.
\end{proposition}

\begin{proof}
For the exponential law the weight of $Z^*_i$ is $\frac{N-i}{N-1}$. Up to location and scale the other generalized Pareto
laws are the laws of $\sigma U^\kappa$, where $U$ is uniform on $(0,1)$ and either $\sigma=1$ and $-\frac12<\kappa<0$, or
$\sigma=-1$ and $\kappa>0$. Then $X_{(j)}=\sigma W_j$ with $W_j=(B_1\cdots B_j)^\kappa$, where $B_1$ is the largest one of
$N$ uniform variables and $B_j$ is the quotient of the $j$th and the $(j-1)$st largest one. These quotients are
independent, and $B_j$ has the density $lx^{l-1}$ on $(0,1)$ with $l=N+1-j$. So $e_j:=\E B_j^\kappa=\frac l{l+\kappa}$ and
$s_j:=\E W_j^2=s_{j-1}\frac l{l+2\kappa}$, $s_0=1$.

Let $D_1=X_{(1)}$ and $D_j=X_{(j)}-e_jX_{(j-1)}=\sigma W_{j-1}(B_j^\kappa-e_j)$ for $2\le j\le N$. These variables are
uncorrelated, $\E D_j=0$ for $j\ge2$, and a short computation gives $\Var D_j=s_j(1-e_j)^2$. If we form $D^*_j$ in the same
way from the observations, then $\E D^*_1=\theta_1+\theta_2m$ with $m=\E X_{(1)}$, and $\E D^*_j=\theta_1(1-e_j)$ for
$j\ge2$. So $\sum_jl_jD^*_j$ is unbiased for $\theta_2$ if and only if $l_1=\frac1m$ and
$\sum_{j\ge2}l_j(1-e_j)=-\frac1m$, and the variance is minimal if $l_j(1-e_j)$ is proportional to $1/s_j$ for $j\ge2$. The
weight of $Z^*_i$ is the sum of the coefficients of $X^*_{(i+1)},\dots,X^*_{(N)}$, which is
\[
  l_{i+1}+\sum_{j\ge i+2}l_j(1-e_j)=-\frac1{m\lambda}\Bigl(\frac{N-i+\kappa}{\kappa\,s_{i+1}}+\sum_{j=i+2}^N\frac1{s_j}\Bigr),
  \qquad\lambda=\sum_{j=2}^N\frac1{s_j}.
\]
If $\kappa>0$, then $m<0$, and the weight is positive. If $\kappa=-t$ with $0<t<\frac12$, then $m>0$ and the $s_j$
increase. So the sum over $j$ is at most $\frac{N-i-1}{s_{i+1}}$. The other term in the parentheses is
$-\frac{N-i-t}{t\,s_{i+1}}$, and $\frac{N-i-t}t>2(N-i)-1>N-i-1$. Again the weight is positive.
\end{proof}

\section{What remains open}

How large can $\Prob(L<0)$ be for a given small $N$? For $N=3$ the proof in Section~\ref{sec:main} gives laws for which it
is as close to $\frac49$ as we like. For which laws is $L\ge0$ for all $N$? It is enough that $F$ and $1-F$ are
log-concave \cite{B1}. We do not know whether an increasing failure rate, that is, a log-concave function $1-F$, is enough.
Can a weight be negative for one of the usual families without contamination? Numerical integration for $N=5,10,20$ gave
only positive weights for several lognormal, Weibull, gamma and $t$ laws. Papadatos \cite{P} asked the same question for
the BLUE that uses only the partial maxima $\max(X^*_1,\dots,X^*_j)$ of a sequence of observations. We have not studied it.

\section{Programs}

Two programs in Python accompany this paper as ancillary files, with the laws and the printed numbers in the file
\file{examples.json}. They need no other packages and run for less than a minute each. The program \file{verify.py}
computes the moments of the spacings with fractions, for mixtures of exponential laws from the process of deaths in
Section~\ref{sec:two}. It checks the examples of Section~\ref{sec:examples} except the normal one, Table~\ref{tab:two}
(for $N\ge10$ with $80$ decimal digits), the limits in the proof of Theorem~\ref{thm:two} for $N\le10$, the signs of the
$x_k$ for $N=216$, and the formulas of Section~\ref{sec:remarks}. The program \file{second\_check.py} shares no code with
the first one. It uses the covariance matrix of the order statistics or integrals of powers of $1-F$, finds negative
weights for laws as in Theorem~\ref{thm:main}(b) and (c) with explicit parameters, simulates the example with $N=20$, and
computes the example with the normal law in floating point. The proofs do not use the programs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}